\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\orient}{or}
\title[Three-Dimensional Manifold Charney--Davis Conjecture]{The Three-Dimensional Manifold Charney--Davis Conjecture}
\author{Y. T. Miah}
\date{23 December 2026}
\hypersetup{pdftitle={The Three-Dimensional Manifold Charney\textendash Davis Conjecture},pdfauthor={Y. T. Miah}}
\begin{document}
\begin{abstract}
Bibby, Odesky, Wang, Wang, Zhang and Zheng conjectured that the
number of edges in a connected closed flag three-manifold detects its
first Betti number. We prove their sharp inequality over every field
$\F$: $f_1-5f_0+16\ge16\dim_{\F}H_1(L;\F)$. Removing the vertex cones
of the associated Coxeter complex leaves a four-manifold whose boundary
components are copies of $L$. In each finite cover, ordinary duality
controls the possible loss of boundary homology by the third Betti
number of the coned complex. Its normalized infimum vanishes. The orientation double gives the bound also
for nonorientable $L$ in characteristic different from two. As a
consequence, a flag rational homology three-sphere with $f_1-5f_0+16<16$
is an integral homology sphere.
\end{abstract}
\maketitle

\section{Introduction}
A simplicial complex is \emph{flag} if every set of pairwise adjacent
vertices spans a simplex. Write $f_i(L)$ for the number of its
$i$-dimensional simplices. For a closed triangulated three-manifold set
\[
 \gamma_2(L)=f_1(L)-5f_0(L)+16,
 \qquad b_i(L;\F)=\dim_{\F}H_i(L;\F).
\]
The first quantity is the coefficient $\gamma_2$ of the usual $\gamma$-vector.
Bibby, Odesky, Wang, Wang, Zhang and Zheng proposed the lower bound
$\gamma_2\ge16b_1$ for flag three-manifolds
\cite[Conjecture 5.6]{Bibby2020}. We prove the following connected,
closed form over an arbitrary coefficient field.

\begin{theorem}\label{thm:main}
Let $L$ be a finite connected closed simplicial three-manifold that is
flag, and let $\F$ be any field. Then
\begin{equation}\label{eq:main}
 f_1(L)-5f_0(L)+16\ \ge\ 16 b_1(L;\F).
\end{equation}
\end{theorem}

The original Charney--Davis question concerns an alternating face sum
for an odd-dimensional flag homology sphere \cite{CharneyDavis1995}.
For a three-sphere it asks for $\gamma_2\ge0$, not for a positive
multiple of a Betti number. The case $d=3$ of Adamaszek's earlier
flag-manifold conjecture \cite[Conjecture~8.41]{Adamaszek2012} is
also precisely $\gamma_2\ge0$; it has no Betti correction. Bibby et al.\ proposed the stronger
manifold inequality \eqref{eq:main} and already constructed sharp
examples with every positive first Betti number
\cite[Proposition~5.10]{Bibby2020}. Connectedness is essential with
this normalization. The boundary of the four-dimensional cross-polytope
is flag and has eight vertices and 24 edges. Two disjoint copies
have $b_1=0$ but $f_1-5f_0+16=-16$.

Choi's preprint \cite[Theorems~1.2 and~1.3]{Choi2026} claims
nonnegativity of all $\gamma$-numbers for flag $\mathbb F_2$-homology
spheres, with a characterization of equality for $\gamma_2$ in
dimensions at least three. These are stronger conclusions about
spheres, but their hypotheses exclude manifolds with positive
mod-two first Betti number. Neither nonnegativity nor its equality
case supplies the term $16b_1(L;\F)$ in \eqref{eq:main}.
For instance the lens space $L(3,1)$ is an $\mathbb F_2$-homology
sphere, but $b_1(L(3,1);\mathbb F_3)=1$. On a flag triangulation of
that same space, nonnegativity gives zero as a lower bound; taking
$\F=\mathbb F_3$ in \eqref{eq:main} gives 16.

There are several relevant antecedents. Davis and Okun proved the
ordinary $L^2$-vanishing theorem for a flag two-sphere
\cite[Theorem 10.4.1]{DavisOkun2001}. The all-field version of this
sphere result is also known; it is stated explicitly by Avramidi, Okun
and Schreve in \cite[Proposition 5.13(1)]{AOSBranched2026}.
Their vertex-deletion lemma \cite[Lemma 3.2]{AOSEdge2024} supplies the
link-vanishing mechanism used below. In ordinary coefficients
Davis--Okun already give planar-subcomplex vanishing and the upper
degrees for full subcomplexes of a flag complex with spherical links
in codimensions at most three
\cite[Theorems~11.3.1 and~11.4.1]{DavisOkun2001}.
Mogilski's weighted theorem also
contains, at weight one, the ordinary vanishing in degrees above two for
a flag three-manifold nerve \cite[Theorem 1.6]{Mogilski2016}.
We give the required all-field deductions explicitly, then retain the
homology of the boundary created by removing vertex cones. It is that
boundary homology which yields the lower bound in
\eqref{eq:main}.

Other lower-bound theorems use different combinations of faces.
For a normal three-dimensional pseudomanifold the bound of Murai and
Novik \cite[Theorem~1.1]{MuraiNovik2017} is
$g_2=f_1-4f_0+10\ge10d(\pi_1)$, not a bound of the same form on
$\gamma_2=g_2-f_0+6$. For balanced, connected three-manifolds
\cite[Theorem~1.4]{JKMNS2018} gives
$2\gamma_2+f_0-8\ge24b_1$. Flagness does not imply balancedness:
the join of a five-cycle and a four-cycle is a flag three-sphere
whose graph requires five colours.

A stronger bound holds in an important smaller class. For order complexes of semi-Eulerian simplicial posets of rank
five that are Buchsbaum over $\F$
\cite[preprint, Remark~6.5]{Juhnke2024}, the lower bound is
$32\widetilde b_1+16\widetilde b_2$; for an $\F$-orientable
three-manifold this becomes $48b_1$. For the barycentric subdivision of a closed three-manifold triangulation,
counting faces and strict inclusions gives
$\gamma_2(\operatorname{sd} L)=8f_1(L)-16f_0(L)+16$.
Thus even the orientable bound on the subdivision gives only
$f_1(L)\ge2f_0(L)-2+6b_1(L;\F)$ on the original triangulation,
not \eqref{eq:main}.

The division coefficients and their absolute finite-cover formula come
from Avramidi--Okun--Schreve \cite[\S3]{AOS2024}. For the numerical
inequality it suffices to read Sections~\ref{sec:coefficients},
\ref{sec:vanishing}, \ref{sec:truncation} (the finite-cover proof)
and~\ref{sec:orientation}. Applying absolute approximation also to
the truncated cover proves the stronger boundary surjection in
Section~\ref{sec:truncation}. Section~\ref{sec:relative} supplies
a separate, optional relative proof of that surjection. It is a statement
with division-ring coefficients, not one for every individual finite
quotient.

\section{Coxeter covers and one coefficient system}\label{sec:coefficients}

\subsection{The groups and the cubical complex}
For a finite flag complex $T$, with vertex set $V(T)$, let
\[
 W_T=\left\langle s\in V(T)\ \middle|\ s^2=1,
       \ st=ts\text{ when }\{s,t\}\in T\right\rangle.
\]
Its abelianization is $(\Z/2)^{V(T)}$. Denote the kernel of this parity
map by $C_T$ and put $d_T=2^{|V(T)|}=[W_T:C_T]$.
The cubical Davis complex $\Sigma_T$ has vertex set $W_T$ and one
$j$-cube for each coset of the special subgroup generated by a
$j$-vertex simplex of $T$. Here the empty simplex supplies the vertices.
Its vertex links are $T$, and the complex is contractible; these are the
standard Davis-complex properties recalled in
\cite[\S\S5--6]{DavisOkun2001}. The stabilizer of a cube is conjugate
to the elementary abelian group on its labels. Parity is injective on
each such stabilizer. Thus $C_T$ acts freely and cocompactly on
$\Sigma_T$. In particular $C_T$ is torsion-free.

We will use residual torsion-free nilpotence and virtual RFRS for $C_T$.
The following explicit embedding verifies that the usual Artin-group
inputs apply to this particular subgroup. Let $A_T$ be the right-angled
Artin group, generated by $a_s$ with the same commuting-edge relations.
For each $s$, let $\epsilon_s$ invert $a_s$ and fix all other generators.
These commuting automorphisms define an action of $(\Z/2)^{V(T)}$.
There is a homomorphism
\begin{equation}\label{eq:embedding}
 W_T\longrightarrow A_T\rtimes(\Z/2)^{V(T)},
 \qquad s\longmapsto(a_s,\epsilon_s).
\end{equation}
Indeed $(a_s,\epsilon_s)^2=1$, and the images of adjacent generators
commute. Conversely, sending $a_s$ to $s$ and every $\epsilon_s$ to
$1$ defines a homomorphism to $W_T$: inversion of a generator becomes
trivial after imposing its square relation. The composite with
\eqref{eq:embedding} is the identity. The map is therefore injective,
and its restriction to $C_T$ lands in $A_T$ because its second
coordinate is parity.

Right-angled Artin groups are residually torsion-free nilpotent, and
this property passes to subgroups; see the discussion following
\cite[Corollary 3.7]{AOS2024}. Their subgroups are virtually RFRS,
as recalled in \cite[Introduction]{Kielak2020}. Consequently both
properties hold for $C_T$. No assertion about arbitrary groups with
unrelated residual properties is required below.

\subsection{Division coefficients and normalizations}
For a residually torsion-free nilpotent group $G$, choose a
bi-invariant order and let $D_G$ be the division closure of $\F G$ in
the resulting Malcev--Neumann field. This is the Hughes-free division
ring of \cite[\S3]{AOS2024} and is independent, up to isomorphism
over $\F G$, of the choice of order. The groups $C_T$ above are
examples.
We use the subgroup compatibility, induction and finite-index formulas
of \cite[\S3]{AOS2024}. When subgroups occur together, we restrict the order of the ambient group. For a free
$G$-complex $Y$ and a cellular subcomplex $Z$, use left cellular chains
and set
\begin{align*}
 H_i^G(Y,Z;D_G)
 &=H_i\bigl(D_G\otimes_{\F G} C_*(Y,Z;\F)\bigr),\\
 h_i^G(Y,Z)&=\dim_{D_G}H_i^G(Y,Z;D_G).
\end{align*}
The division ring has its usual right $\F G$-module structure in this
tensor product. Define
\begin{equation}\label{eq:beta}
 \beta_i(T;\F)=\frac{h_i^{C_T}(\Sigma_T)}{d_T}.
\end{equation}
Thus $b_i(L;\F)$ is ordinary homology of the triangulation, whereas
$\beta_i(L;\F)$ is normalized homology of a different space, its
Coxeter complex. They need not agree: the central map of
Section~\ref{sec:truncation} gives an inequality between the two.
The normalizing constants are indices, interpreted in $\mathbb Q$. For instance, a
factor $1/2$ in a normalized dimension makes sense in characteristic
two; it is not scalar multiplication by $1/2$ in $\F$.

Fix now a larger finite flag complex $T$ and put $\Gamma=C_T$.
If $A$ is a full subcomplex of $T$, its actual induced subcomplex is
\[
 U_A=W_T\Sigma_A\ \subseteq\ \Sigma_T.
\]
Its components are indexed by $W_T/W_A$. Their stabilizers in
$\Gamma$ are conjugates of $C_A$, since the parity map on $W_A$ is
the coordinate inclusion into the parity map on $W_T$.
There are $d_T/d_A$ orbits of components under $\Gamma$.
Induction and extension of scalars over division rings therefore give
\begin{equation}\label{eq:induced}
 \frac{h_i^\Gamma(U_A)}{d_T}=\beta_i(A;\F).
\end{equation}
We always use these actual subcomplexes when comparing different nerves.
For a nested pair $A\subseteq B$ of full subcomplexes, the notation
$\beta_i(B,A;\F)$ means the similarly normalized dimension of
$(U_B,U_A)$ in the fixed ambient group. It agrees with the intrinsic
normalization by induction.

The cellular short exact sequence of a pair is split in every degree:
choose representatives of the cells in the subcomplex and then the
remaining cells. The same is true for the cellular sequence of a union
and its intersection. Tensoring these sequences with $D_\Gamma$
therefore preserves exactness and yields the usual pair, triple and
Mayer--Vietoris homology sequences. This is a degreewise splitting
argument; it does not assume that $D_\Gamma$ is flat over the
nonamenable group algebra $\F\Gamma$.

\section{Relative approximation and dimension duality}\label{sec:relative}

This section supplies an optional alternative proof of the
boundary-surjection lemma. Neither the main numerical inequality
nor the first proof of that lemma requires a relative approximation
theorem. The manifold used later has a regular Coxeter cover which need not be
its universal cover. Duality is available on every finite intermediate
manifold, but not a priori on the singular Coxeter complex. The next
two results let us use those finite dualities without asserting a
division-ring duality on an arbitrary complex. The regular cover and
its deck group stay fixed on both sides of the approximation.

\begin{proposition}\label{prop:relative}
Let $\Gamma$ be a finitely generated residually torsion-free nilpotent
group. Let $(Y,Z)$ be a cellular pair with a free $\Gamma$-action and
finite quotient. Then
\begin{equation}\label{eq:relativeinf}
 h_i^\Gamma(Y,Z)
 =\inf_{\substack{H\le\Gamma\\{}[\Gamma:H]<\infty}}
       \frac{b_i(Y/H,Z/H;\F)}{[\Gamma:H]}.
\end{equation}
The quotients on the right are the actual finite intermediate quotients
of this fixed pair.
\end{proposition}

\begin{proof}
The absolute statement is \cite[Theorem 3.6]{AOS2024}. We give its
relative chain argument to specify the approximation input.
The complex $C_*(Y,Z;\F)$ is finite free over $\F\Gamma$ in each
degree. If its free rank in degree $i$ is $n_i$ and its two adjacent
differentials are $\partial_i,\partial_{i+1}$, then
\begin{equation}\label{eq:tworanks}
 h_i^\Gamma(Y,Z)
 =n_i-\rank_{D_\Gamma}\partial_i
       -\rank_{D_\Gamma}\partial_{i+1}.
\end{equation}
This identity is the reason that the same matrix argument applies to
relative chains.

First let $H$ be any finite-index subgroup of $\Gamma$.
Restricting the cellular complex to $\F H$ multiplies its division
homology dimension by $[\Gamma:H]$
\cite[Lemma 3.3]{AOS2024}. The group $H$ is again residually
torsion-free nilpotent. The rank-stabilization argument in
\cite[Theorem 3.2]{AOS2024} supplies a sufficiently deep torsion-free
nilpotent quotient of $H$ in which the ranks of the required
differentials are unchanged. Apply it simultaneously to the finite
list of matrices in question: the entries of the reducing row and
column matrices, \emph{and their inverses}, are included in the same
finite list before choosing the quotient. Thus their inverse
identities and the rectangular rank normal forms survive together.

The local augmentation comparison of
\cite[Lemma 3.5]{AOS2024} says that specializing those quotient
matrices to $\F$ cannot increase their ranks. Applying
\eqref{eq:tworanks} gives
\[
 [\Gamma:H]h_i^\Gamma(Y,Z)
 \le b_i(Y/H,Z/H;\F).
\]
The argument is carried out for each $H$, so this proves the
inequality from left to right in \eqref{eq:relativeinf}.

For the converse, first stabilize both ranks in
\eqref{eq:tworanks} over a single finitely generated torsion-free
nilpotent quotient $N$ of $\Gamma$. The projected matrices form a
finite free $\F N$-chain complex. The group $N$ is residually finite
and amenable, and its group algebra is a domain. Choose a descending
residual chain of finite-index normal subgroups of $N$.
Linnell--L\"uck--Sauer \cite[Theorem 0.2(ii)]{LLS2011} applies to
this finite free chain complex, with the given arbitrary field $\F$.
It identifies its Ore homology dimension with the limit of its
normalized homology dimensions on the finite quotients.
At this nilpotent step Ore localization is flat, so that its
homology dimension is the rank expression
\eqref{eq:tworanks}, already equal to $h_i^\Gamma(Y,Z)$.

The inverse images in $\Gamma$ of the subgroups in this chain have
the same indices as the subgroups of $N$. The finite coinvariant
chain complexes are exactly those of the corresponding quotients
$(Y/H,Z/H)$. Consequently these actual finite intermediate quotients
approximate $h_i^\Gamma(Y,Z)$ arbitrarily closely. Their infimum is
at most that number, proving the other inequality.
If $N$ is trivial, the same assertion is already an equality for
the coinvariant complex, so no tower is needed.
\end{proof}

\begin{remark}\label{rem:gluing}
There is also a direct way to see that the printed absolute infimum
formula determines the relative one. Glue $m$ copies of $Y$ by the
identity on their common subcomplex $Z$. The result $Y_m$ is again a
free cocompact $\Gamma$-complex, and there is a chain isomorphism
\[
 C_*(Y_m;\F)\cong C_*(Y;\F)
       \oplus C_*(Y,Z;\F)^{\oplus(m-1)}.
\]
The first copy supplies the first summand; for each further copy use
its inclusion minus the first inclusion. This difference vanishes on
$C_*(Z)$ and hence factors through the relative complex. On cells
outside $Z$ the change of basis is triangular with diagonal entries
one. It survives every coefficient change and every finite quotient,
including in characteristic two.

For a fixed degree write $a,r$ for the two division dimensions and
$a_H,r_H$ for the corresponding finite-quotient dimensions divided by
$[\Gamma:H]$. The absolute formula gives
\[
 a=\inf_H a_H,\qquad
 a+(m-1)r=\inf_H\{a_H+(m-1)r_H\}.
\]
The second right-hand side is at least
$a+(m-1)\inf_Hr_H$, so $r\ge\inf_Hr_H$.
For each fixed $H$ it also gives
$r\le r_H+(a_H-a)/(m-1)$. Letting $m$ tend to infinity and then
taking the infimum over $H$ proves the reverse inequality. This
argument avoids subtracting unrelated infima. The proof above
additionally records the precise finite-chain approximation used in
the relative setting.
\end{remark}

\begin{corollary}\label{cor:duality}
Suppose $Y$ is a connected $d$-dimensional manifold with collared
boundary $Z$, equipped with a free cocompact action of a group
$\Gamma$ as in Proposition~\ref{prop:relative}. If
$\operatorname{char}\F\ne2$, assume that $Y$ is oriented and the
$\Gamma$-action preserves orientation. Then
\begin{equation}\label{eq:duality}
 h_i^\Gamma(Y,Z)=h_{d-i}^\Gamma(Y).
\end{equation}
In characteristic two no orientation hypothesis is required.
\end{corollary}

\begin{proof}
Every quotient $Y/H$ occurring in
Proposition~\ref{prop:relative} is a compact manifold with boundary
$Z/H$. Under the stated hypothesis it is oriented, or has
characteristic-two coefficients. Ordinary Poincar\'e--Lefschetz
duality gives
\[
 b_i(Y/H,Z/H;\F)=b_{d-i}(Y/H;\F)
\]
for each of these same subgroups $H$. Divide by $[\Gamma:H]$ and
take the two equal infima, using the relative and absolute formulas.
\end{proof}

The assumption concerns the action as well as the upstairs manifold.
In the application below the truncation is invariant under the full
Coxeter group, and its orientation character is trivial on the
commutator. Thus the corollary applies to every finite intermediate
cover used in the proof.

\section{Sphere and link vanishing}\label{sec:vanishing}

We give the low-dimensional vanishing arguments in the coefficient
system of Section~\ref{sec:coefficients}. Deleting vertices from a two-sphere introduces full subcomplexes of
circles as links. In the reverse direction, building a three-manifold
one vertex at a time introduces full subcomplexes of two-spheres.
We work through the dimensions in that order. What will be needed is
vanishing in degrees three and four of the Coxeter complex of the
three-manifold, not vanishing of its ordinary homology.

\begin{lemma}\label{lem:sphere}
If $S$ is a finite flag triangulation of the two-sphere, then
$\beta_i(S;\F)=0$ for every $i$ and every field $\F$.
\end{lemma}

\begin{proof}
Davis--Okun \cite[Theorem 10.4.1]{DavisOkun2001} gives ordinary
first $L^2$-Betti number zero for $W_S$, hence also for its
finite-index commutator $C_S$. The group $C_S$ is finitely generated
and virtually RFRS by Section~\ref{sec:coefficients}. It is infinite:
a flag two-sphere is not a simplex, so its graph has two nonadjacent
vertices; their generators give an infinite dihedral retract of $W_S$.
Kielak's virtual-fibering theorem
\cite[Theorem 5.3]{Kielak2020} therefore supplies a finite-index
subgroup $H\le C_S$ and a surjection $H\to\Z$ whose kernel $K$
is finitely generated. Finite presentation of $K$, or a fibering of
a finite cover as a manifold, is not required.

Choose a preimage $t$ of $1\in\Z$. For every positive integer $m$,
the preimage $H_m$ of $m\Z$ is generated by $t^m$ and a fixed
finite generating set of $K$. Thus
\begin{equation}\label{eq:kernelbound}
 b_1(H_m;\F)\le d(K)+1,
 \qquad [C_S:H_m]=[C_S:H]m,
\end{equation}
where $d(K)$ is the size of that generating set. The estimate holds
for every coefficient field, including when its characteristic
divides $m$. Since $\Sigma_S$ is contractible, its quotients by these
subgroups compute the displayed group Betti numbers. The absolute
infimum formula and \eqref{eq:kernelbound} give
$\beta_1(S;\F)=0$.

The quotient $\Sigma_S/C_S$ is a closed oriented aspherical
three-manifold. To see the orientation assertion, the contractible
three-manifold $\Sigma_S$ is orientable and the full $W_S$-action
has an orientation character; every character to $\{\pm1\}$
vanishes on its commutator. Every connected finite cover is therefore
oriented and satisfies $b_2=b_1$ and $b_0=b_3=1$ over $\F$.
Apply the same covers $\Sigma_S/H_m$ and the infimum formula.
The normalized dimensions in degrees zero through three all tend
to zero. Higher degrees vanish by dimension.
\end{proof}

Chen's recent preprint \cite[Theorem~1.1]{ChenHyperbolic} claims
the same all-field vanishing in odd dimensions for complete
finite-volume real hyperbolic manifolds with virtually RFRS
fundamental group. It gives an alternative for a commutator
quotient having such a hyperbolic structure, not for every
flag two-sphere in Lemma~\ref{lem:sphere}. For example, when the
nerve is the boundary of an octahedron, the group $C_S$ is
$\mathbb Z^3$ and its quotient of $\Sigma_S$ is a three-torus.
Nor is $\Sigma_L/C_L$ for a general three-manifold nerve even a
topological four-manifold at its vertices: their links are $L$.
The present argument does not assume hyperbolicity.

This argument imports the ordinary sphere theorem and a virtual
epimorphism with finitely generated kernel. It uses no approximation
claim along arbitrary positive-characteristic towers. The conclusion
of Lemma~\ref{lem:sphere} is, as already noted, also stated in
\cite[Proposition 5.13(1)]{AOSBranched2026}.

\begin{lemma}\label{lem:circle}
If $A$ is a full subcomplex of a finite flag triangulation of a circle,
then $\beta_i(A;\F)=0$ for $i\ge2$.
\end{lemma}

\begin{proof}
The full circle has a closed oriented aspherical surface as its
commutator quotient. Its group is infinite and residually finite,
so it has finite-index subgroups of unbounded index. The top Betti
number of each connected surface cover is one. The infimum formula
gives degree-two vanishing, and higher degrees vanish by dimension.

A proper full subcomplex is a disjoint union of paths and isolated
vertices, possibly empty. Its Coxeter group is virtually free.
For completeness, removing a leaf expresses the group as an amalgam
of the remaining Coxeter group and $(\Z/2)^2$ over $\Z/2$;
an isolated vertex supplies a free factor $\Z/2$. Iteration gives
a finite graph of finite groups. Its torsion-free finite-index
commutator acts freely on the corresponding tree, so it is free.
Its homology with any module coefficients is zero above degree one.
This proves the assertion for every proper full subcomplex as well.
\end{proof}

\begin{lemma}\label{lem:interval}
Let $cA$ be the cone on a finite flag complex $A$. With the ambient
normalization of \eqref{eq:induced},
\begin{align}
 \beta_i(cA;\F)&=\tfrac12\beta_i(A;\F),
       \label{eq:coneabsolute}\\
 \beta_i(cA,A;\F)&=\tfrac12\beta_{i-1}(A;\F)
       \quad(i\ge1).\label{eq:conerelative}
\end{align}
\end{lemma}

\begin{proof}
The Davis complex of $cA$ is $[-1,1]\times\Sigma_A$.
In the actual induced pair $(U_{cA},U_A)$, the subcomplex $U_A$
meets each product component in \emph{both} endpoint copies of
$\Sigma_A$. Its relative chain complex is therefore the suspension
of the chains of $\Sigma_A$. The absolute product has the same
homology as $\Sigma_A$. There are half as many orbits of product
components as endpoint components, since $d_{cA}=2d_A$.
Induction gives both formulas. The argument uses an interval with
two endpoints and an index count; no averaging over a group of
order two is involved.
\end{proof}

\begin{proposition}\label{prop:planar}
If $A$ is any full subcomplex of a finite flag two-sphere $S$, then
\[
 \beta_2(A;\F)=\beta_3(A;\F)=0.
\]
\end{proposition}

For ordinary and mod-two coefficients this is also a special case of
Choi's claimed Corollary~4.8 \cite{Choi2026}: take ambient sphere
dimension two and $2i>3$. That statement by itself does not give the
odd-characteristic cases or the later relative estimate.

\begin{proof}
Work throughout in the ambient group $C_S$. Delete the vertices
of $S\setminus A$ one at a time, always taking full subcomplexes,
and write $S=A_0\supset A_1\supset\cdots\supset A_r=A$.
If the vertex removed at stage $j$ is $v$, then
\[
 A_j=A_{j+1}\cup cT_j,
 \qquad A_{j+1}\cap cT_j=T_j,
\]
where $T_j$ is the full subcomplex of the circle $\lk_S(v)$ on
the remaining adjacent vertices. The corresponding statement is
an actual union of induced Davis subcomplexes. Excision and
Lemmas~\ref{lem:circle} and~\ref{lem:interval} give
\[
 h_3^{C_S}(U_{A_j},U_{A_{j+1}})=0.
\]
Successive triple sequences give
$H_3^{C_S}(U_S,U_A;D_{C_S})=0$.
The pair sequence now makes $H_2^{C_S}(U_A;D_{C_S})$ inject into
$H_2^{C_S}(U_S;D_{C_S})$, which is zero by
Lemma~\ref{lem:sphere}. In top degree, inclusion of the cellular
chain complexes is injective, there are no degree-four chains,
and $H_3^{C_S}(U_S;D_{C_S})=0$.
Thus $H_3^{C_S}(U_A;D_{C_S})=0$ as well.
Normalize by $d_S$ and use \eqref{eq:induced}.
\end{proof}

\begin{proposition}\label{prop:top}
For every finite closed flag simplicial three-manifold $L$,
\begin{equation}\label{eq:topvanish}
 \beta_3(L;\F)=\beta_4(L;\F)=0.
\end{equation}
\end{proposition}

\begin{proof}
Build $L$ by adding its vertices in any order and taking the full
subcomplex on the vertices already present. At each stage the new
piece is $cA_v$, where $A_v$ is a full subcomplex of the actual
two-sphere $\lk_L(v)$. Proposition~\ref{prop:planar} gives
$\beta_2(A_v;\F)=\beta_3(A_v;\F)=0$.
The absolute cone formula gives vanishing of the cone piece in
degrees three and four. In degree four the next term of the
Mayer--Vietoris sequence is degree three of the intersection; in
degree three it is degree two of the intersection. Both are zero.
Starting with the empty complex, induction proves
\eqref{eq:topvanish} in the one ambient group $C_L$.
\end{proof}

This is the all-field instance of the vertex-deletion mechanism in
\cite[Lemma 3.2]{AOSEdge2024}. Its ordinary specialization is
already contained in \cite[Theorem 1.6]{Mogilski2016}.
In fact the absolute vanishing used for the numerical theorem can
be read directly from that published lemma. When deleting vertices
from a flag two-sphere, each remaining vertex link is a full
subcomplex of a circle. Its degree-two Betti number vanishes by
Lemma~\ref{lem:circle}; the one-sided inequality of
\cite[Lemma~3.2]{AOSEdge2024} therefore bounds the degree-two
number of every resulting full subcomplex by that of the sphere,
namely zero. The same one-sided clause in degree three gives degree-three
vanishing as well, because the restricted circle links have no
degree-three homology by dimension. Thus this route does not even
require the top-chain injection above. When inserting vertices into $L$, these two
vanishings give the equality clause of the same published lemma
in degree three. The empty nerve has zero third Betti number,
so $\beta_3(L;\F)=0$ without computing any relative
finite-cover homology. Degree four, though not needed for the
numerical route, is already a direct instance of
\cite[Theorem~6.3]{AOSEdge2024}: every triangle in $L$ lies in
two tetrahedra, its required links are connected, and $L$ is not
the fourfold join of three-point sets, whose triangular faces lie
in three tetrahedra.
No orientation or global homology-sphere condition was needed in
Proposition~\ref{prop:top}.

\section{Removing the vertex cones}\label{sec:truncation}

We first prove Theorem~\ref{thm:main} when $L$ is orientable, or
when $\operatorname{char}\F=2$. Put
\[
 \Gamma=C_L,\qquad d=2^{f_0(L)},\qquad D=D_\Gamma,
 \qquad \Sigma=\Sigma_L.
\]
Choose small disjoint conical neighborhoods of every original vertex
of $\Sigma$, with the same choice at all vertices under the full
$W_L$-action. Let $X$ be the complement of their interiors and
let $B=\partial X$. The nonempty simplex links of $L$ are spheres,
so every nonvertex point of $\Sigma$ is a manifold point. Thus
$X$ is a PL four-manifold with collared boundary. It is connected:
paths through a removed vertex can be rerouted through its connected
link $L$.

There are $d$ orbits of boundary components under $\Gamma$, each
component being a copy of $L$ with trivial stabilizer. In particular
\begin{equation}\label{eq:boundary}
 H_j^\Gamma(B;D)\cong D^d\otimes_{\F}H_j(L;\F).
\end{equation}
The action on $X$ is free and cocompact. Its quotient is an actual
compact manifold with boundary. The regular cover $X\to X/\Gamma$
is sufficient for Proposition~\ref{prop:relative}; no claim that
$X$ is simply connected is made or used.

Suppose that $L$ is oriented. The orientation character of $X$
restricts trivially to the fundamental group of each boundary
component, because that component is oriented and has a collar.
Attaching cones to all boundary components restores the contractible
complex $\Sigma$. Van Kampen's theorem therefore says that the
boundary groups normally generate $\pi_1(X)$. The orientation
character is consequently trivial, so $X$ is orientable.
The full $W_L$-action on $X$ has a sign character, which is
trivial on its commutator $\Gamma$. Hence the $\Gamma$-action
preserves orientation. In characteristic two this discussion is
unnecessary. Thus ordinary duality applies over $\F$ on every finite
intermediate manifold; the same hypothesis also permits the optional
Corollary~\ref{cor:duality} for $(X,B)$.

\subsection{A finite-cover proof of the numerical bound}

There is a short proof of \eqref{eq:main} in the two cases now under
consideration which uses only the \emph{absolute} approximation theorem.
Fix any finite-index $H\le\Gamma$, put $Y=\Sigma/H$, $M=X/H$,
$B_H=B/H$, and let $a=d[\Gamma:H]$ be the number of vertices.
Let $N$ denote the union of the $a$ disjoint closed cones attached
to $M$ along $B_H$ to form $Y$. Since $H_3(N)=H_2(N)=0$, the exact
sequence of $(Y,N)$ and excision give
\[
 H_3(Y;\F)\cong H_3(Y,N;\F)\cong H_3(M,B_H;\F).
\]
Thus $b_1(M;\F)=b_3(Y;\F)$ by ordinary Poincar\'e--Lefschetz
duality for the four-manifold with boundary. Excision in the
\emph{other} pair $(Y,M)$ gives
\[
 H_2(Y,M;\F)\cong H_1(L;\F)^{\oplus a},\qquad H_1(Y,M;\F)=0,
\]
using connectedness of $L$.
The exact sequence
\[
 H_2(Y)\longrightarrow H_2(Y,M)\longrightarrow H_1(M)
              \longrightarrow H_1(Y)\longrightarrow 0
\]
(all coefficients $\F$) has the following rank consequence. Let $r$
be the rank of $H_1(B_H)\to H_1(M)$. Under the cone-pair identification
$H_2(Y,M)\cong H_1(B_H)$, this inclusion is exactly the connecting
map up to sign. In particular $H_1(Y)$ is its cokernel and the map
$H_2(Y)\to H_2(Y,M)$ has rank $a b_1(L;\F)-r$. Thus
\[
 b_1(Y;\F)=b_1(M;\F)-r,\qquad
 b_2(Y;\F)\ge a b_1(L;\F)-r.
\]
Subtracting cancels $r$, leaving
$b_2(Y;\F)-b_1(Y;\F)\ge a b_1(L;\F)-b_1(M;\F)$.
In the Euler sum for $Y$ the remaining negative term is
$-b_3(Y;\F)$ and the two other terms are nonnegative. Counting
$i$-cubes gives $a2^{-i}f_{i-1}(L)$, hence
$\chi(Y)=a\gamma_2(L)/16$ by the face identities in
\eqref{eq:euler}. Consequently
\[
 \frac{\gamma_2(L)}{16}\ge b_1(L;\F)-2\frac{b_3(Y;\F)}{a}.
\]
By the absolute approximation theorem
\cite[Theorem~3.6]{AOS2024} and Proposition~\ref{prop:top},
\[
 \inf_H\frac{b_3(\Sigma/H;\F)}{[\Gamma:H]}=h_3^\Gamma(\Sigma),
 \qquad
 \inf_H\frac{b_3(Y;\F)}{a}=\frac{h_3^\Gamma(\Sigma)}{d}
                             =\beta_3(L;\F)=0.
\]
The second normalization uses $a=d[\Gamma:H]$. Taking covers with this one normalized
Betti number tending to zero proves the desired inequality. No
relative approximation, common minimizing tower or finite quotient
with exactly zero third Betti number is needed. One may sharpen this
finite-stage bookkeeping without any approximation: put
$t=\dim_{\F}\ker(H_2(Y)\to H_2(Y,M))$.
Connectedness gives $b_0(Y)=1$, and the same cone-to-boundary
identification in degree four gives
$b_4(Y)=\dim H_4(M,B_H)=1$ under the present orientation hypothesis.
Substitution in the Euler sum now gives the exact identity
\[
 t=a\left(\frac{\gamma_2(L)}{16}-b_1(L;\F)\right)
                  +2\bigl(b_3(Y;\F)-1\bigr).
\]
In particular along any covers realizing the zero normalized
third Betti number with degrees tending to infinity, $t/a$
tends to the excess in parentheses.

For comparison, Chen \cite[Corollary~A.1]{ChenHyperbolic} claims
a stronger form of absolute approximation for the finite complex
$Y_0=\Sigma/\Gamma$, whose universal cover is $\Sigma$.
If correct, it implies the following conditional strengthening.
Given $\varepsilon>0$ there is a finite-index $H_0\le\Gamma$
such that every finite-index $H\le H_0$ and every nonzero finite-dimensional
right $\F H$-module $V$ satisfy
\[
 \frac{\dim_\F H_3(\Sigma/H;V)}
 {[\Gamma:H]\dim_\F V}<\varepsilon.
\]
Here Proposition~\ref{prop:top}, not that approximation theorem,
identifies the limit as zero. The refinements must lie inside $H_0$;
large index by itself is not the assertion. Nor does the result as
stated apply to the regular truncation cover without identifying its
fundamental group. We do not use this preprint in our proof.

In characteristic zero, the vanishing input for this numerical proof
has a wholly classical route. By Davis--Okun
\cite[Theorem~11.3.1]{DavisOkun2001}, the ordinary third $L^2$-Betti
number vanishes. The space $\Sigma/\Gamma$ is a finite complex with
universal cover $\Sigma$ and residually finite fundamental group
$\Gamma$. L{\"u}ck's approximation theorem
\cite[Theorem~0.1]{Luck1994} makes the normalized rational third Betti
numbers tend to zero along a nested normal residual chain. Extension
of scalars from $\mathbb Q$ leaves the finite Betti numbers unchanged.
This recovers the characteristic-zero case via the same finite
argument, not a characteristic-$p$ approximation along that chain.

Two examples clarify what approximation does not say. First, whenever
$b_1(L;\F)>0$ the finite-level map $H_2(Y)\to H_2(Y,M)$ is
\emph{not} surjective, over any field and for any $H$ above.
Indeed $\Sigma/W_L$ is the Davis chamber, the cone on the barycentric
subdivision of $L$ \cite[\S6.1--6.1.1]{DavisOkun2001}. Choose the
truncation at a fixed small radial level in each chamber. Since
$W_L$ acts simply transitively on the original vertices, the quotient
$X/W_L$ is this chamber with its cone tip removed up to that level,
a product $|L|\times[0,1]$. The composite
\[
 M=X/H\longrightarrow X/W_L\longrightarrow |L|
\]
restricts to a homeomorphism on each component of $B_H$: a single
small vertex link maps without identifications onto the truncating
cross-section. Thus the inclusion of any boundary component into
$M$ is split injective on homology; in particular the rank $r$
above is at least $b_1(L;\F)>0$. By exactness this is precisely
the obstruction to the displayed finite-level surjectivity. Moreover
$b_3(Y)=b_1(M)\ge r\ge b_1(L;\F)$, so the zero infimum is not
attained when $b_1(L;\F)>0$.

Second, increasing covering degree alone need not make normalized
third Betti numbers small. Take $L=C_5*C_5$, the join of two
five-cycles. Its commutator quotient is a product of two genus-five
surfaces: for one $C_5$ the quotient has $32$ vertices, $80$ edges
and $40$ squares. A degree-$m$ cyclic cover in the first surface
factor alone has third Betti number $8m+12$ by the product formula,
and $a=2^{10}m$. This ratio tends to $1/128$, not to zero.
Using degree-$m$ covers in \emph{both} factors gives $16m+4$ over
$2^{10}m^2$, tending to zero as required by the infimum. The first
sequence retains the entire second group and is not a residual chain.

\subsection{The stronger boundary surjection}
The absolute calculation also gives an actual surjection over the
division ring and concentration of normalized homology, not only the
preceding numerical bound. The relative approximation of
Section~\ref{sec:relative} gives an alternative proof. There are two pairs here. The pair $(\Sigma,X)$ remembers the homology
of the links that were cut off; the pair $(X,B)$ admits manifold
duality. The bridge between them is the inclusion $B\hookrightarrow X$.
Keeping that map, rather than just its source and target dimensions,
is what allows high-degree vanishing to detect $H_1(L;\F)$.

\begin{lemma}\label{lem:boundarysurjection}
Under these hypotheses,
\[
 H_1^\Gamma(\Sigma;D)=0,
 \qquad
 H_2^\Gamma(\Sigma;D)\longrightarrow
          D^d\otimes_{\F}H_1(L;\F)
 \quad\text{is surjective}.
\]
\end{lemma}

\begin{proof}
Excision for the removed cones gives
\begin{equation}\label{eq:cones}
 H_i^\Gamma(\Sigma,X;D)
   \cong D^d\otimes_{\F}\widetilde H_{i-1}(L;\F).
\end{equation}
For $i\ge2$, the connecting map in the pair sequence is the
inclusion-induced map from the boundary into $X$, under
\eqref{eq:boundary} and \eqref{eq:cones}. This follows from the
connecting map of a cone pair and naturality. In particular these
are compatible identifications of maps, not just equal dimensions.

At every finite index $H\le\Gamma$, the calculation above gave
$b_1(X/H;\F)=b_3(\Sigma/H;\F)$. The same indices normalize both
sides. The absolute Theorem~3.6 of \cite{AOS2024}, applied once
to $X$ and once to $\Sigma$, therefore gives
\[
 h_1^\Gamma(X)=h_3^\Gamma(\Sigma)=0.
\]
Indeed it applies to each free cocompact $\Gamma$-complex, not only
to a universal cover. It uses just the intermediate quotients of
the given regular cover. Its simply connected corollary identifying
all finite covers of a base space is not needed.

For comparison, Section~\ref{sec:relative} gives a second route
to this zero. By Proposition~\ref{prop:top}, the groups
$H_4^\Gamma(\Sigma;D)$ and $H_3^\Gamma(\Sigma;D)$ vanish.
The degree-four part of the sequence for $(\Sigma,X)$ therefore
shows that
\[
 H_3^\Gamma(B;D)\longrightarrow H_3^\Gamma(X;D)
 \quad\text{is an isomorphism}.
\]
The next part shows that
$H_2^\Gamma(B;D)\to H_2^\Gamma(X;D)$ is injective.
Insert these two maps into the exact sequence of the actual
manifold pair $(X,B)$:
\[
 H_3^\Gamma(B;D)\longrightarrow H_3^\Gamma(X;D)
 \longrightarrow H_3^\Gamma(X,B;D)
 \longrightarrow H_2^\Gamma(B;D)
 \longrightarrow H_2^\Gamma(X;D).
\]
Exactness gives $H_3^\Gamma(X,B;D)=0$. Dimension duality in
dimension four gives $h_1^\Gamma(X)=0$, hence
$H_1^\Gamma(X;D)=0$.

With either proof of the zero, the cone sequence gives the surjection
\[
 H_2^\Gamma(\Sigma;D)\longrightarrow
 H_2^\Gamma(\Sigma,X;D)
   =D^d\otimes_{\F}H_1(L;\F).
\]
Also $H_1^\Gamma(\Sigma,X;D)=0$ because $L$ is connected.
The preceding zero $H_1^\Gamma(X;D)$ then implies
$H_1^\Gamma(\Sigma;D)=0$.
\end{proof}

We deduce immediately that
\begin{equation}\label{eq:bettilower}
 \beta_2(L;\F)\ge b_1(L;\F).
\end{equation}
The group $\Gamma$ is infinite, by the nonadjacent-generator argument
used for the sphere. Since $\Sigma$ is connected, its degree-zero
homology with division coefficients is zero: a nontrivial
$g\in\Gamma$ has $g-1$ nonzero and therefore invertible in $D$.
Together with Lemma~\ref{lem:boundarysurjection},
Proposition~\ref{prop:top}, and the dimension of $\Sigma$, this
shows that its normalized homology is concentrated in degree two.

There are $d\,2^{-i}f_{i-1}(L)$ orbits of $i$-cubes under
$\Gamma$, with $f_{-1}=1$. Euler characteristic over the division
ring therefore gives
\begin{align}
 \beta_2(L;\F)
 &=1-\frac{f_0}{2}+\frac{f_1}{4}
                  -\frac{f_2}{8}+\frac{f_3}{16}\notag\\
 &=\frac{f_1-5f_0+16}{16}.
       \label{eq:euler}
\end{align}
For the second equality, every triangular face lies in two
tetrahedra, so $f_2=2f_3$, while the Euler characteristic of a closed
three-manifold is zero, giving $f_3=f_1-f_0$.
The integer cell counts are independent of the field. Combining
\eqref{eq:bettilower} and \eqref{eq:euler} proves the theorem in
the oriented case and, without orientation, in characteristic two.

\section{The orientation double and a homology consequence}
\label{sec:orientation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
It remains to suppose that $L$ is nonorientable and
$\operatorname{char}\F\ne2$. Let $L^+\to L$ be the connected
orientation double cover, with its lifted triangulation. A covering
of a flag complex is flag. Indeed the projections of a clique of
lifted vertices form a clique downstairs and hence lie in a simplex.
The lift of that simplex through one chosen vertex contains all the
others, since each incident edge has a unique lift from that vertex.
Thus the lifted clique spans a simplex.

Every face of $L$ has two lifts, so
\begin{equation}\label{eq:doublestats}
 \gamma_2(L^+)=2\gamma_2(L)-16.
\end{equation}
Because two is invertible in $\F$, the chains of the double cover
split into the trivial and sign summands of its deck action. The
sign summand is the orientation local system $\orient_\F$ on $L$.
Ordinary duality with that local system gives
\begin{align}
 b_1(L^+;\F)
 &=b_1(L;\F)+b_1(L;\orient_\F)\notag\\
 &=b_1(L;\F)+b_2(L;\F)
  =2b_1(L;\F)-1.\label{eq:doublebetti}
\end{align}
The last equality uses $\chi(L)=0$, $b_0(L;\F)=1$ and
$b_3(L;\F)=0$ in this nonorientable case with characteristic different from two.
Apply the already proved oriented bound to $L^+$ and substitute
\eqref{eq:doublestats}--\eqref{eq:doublebetti}:
\[
 2\gamma_2(L)-16\ge16\bigl(2b_1(L;\F)-1\bigr).
\]
The constants cancel, leaving \eqref{eq:main}.
\end{proof}

There is also an integral reading of the coefficient in the bound.
Write the finitely generated abelian group $H_1(L;\Z)$ in invariant
factor form with free rank $u$ and $v$ nontrivial torsion invariant
factors. The largest $b_1(L;\F)$ over fields equals $u+v$:
if $v>0$, take a prime dividing the smallest invariant factor, hence
all of them; if $v=0$, any field suffices. Here the universal coefficient
theorem has no $H_0$ torsion term. Thus \eqref{eq:main} bounds 16 times
the minimal number of generators of the \emph{abelianization}, not
necessarily of the fundamental group itself.

There is a useful compatibility check with Zheng's upper bound
\cite[full preprint, Theorem~3.4]{ZhengUpper}. For $n$ vertices,
the join of two cycles of lengths $\lfloor n/2\rfloor$ and
$\lceil n/2\rceil$ uniquely maximizes the number of edges, at
$n+\lfloor n^2/4\rfloor$. This is a sphere, so if
$b_1(L;\F)>0$ the upper bound is strict. Hence in this case
\[
 16b_1(L;\F)\ \le\ \gamma_2(L)
   \ \le\ \left\lfloor\frac{(n-8)^2}{4}\right\rfloor-1.
\]
For example the two bounds together require at least 17 vertices if
$b_1(L;\F)=1$ (every flag three-manifold has at least eight).
The upper bound alone, of course, proves no lower bound on $\gamma_2$.

\begin{corollary}\label{cor:homologysphere}
Let $L$ be a finite connected closed flag rational homology
three-sphere. If $\gamma_2(L)<16$, then $L$ is an integral homology
three-sphere.
\end{corollary}

\begin{proof}
The finitely generated group $H_1(L;\Z)$ is finite because its
rational rank is zero. If it were nontrivial, some prime $p$ would
divide its order, and the universal coefficient theorem would give
$b_1(L;\F_p)\ge1$. Theorem~\ref{thm:main} would then imply
$\gamma_2(L)\ge16$, a contradiction. Thus $H_1(L;\Z)=0$.
A rational homology three-sphere is orientable. Integral duality
and the universal coefficient theorem now give $H_2(L;\Z)=0$
and $H_3(L;\Z)=\Z$, as required.
\end{proof}

The proof concerns a three-dimensional nerve and its associated
four-dimensional Coxeter complex. It supplies no higher-dimensional
Singer or Charney--Davis conclusion. Euler-sign questions also arise
in a different geometric setting, that of closed properly convex
real-projective manifolds; the radial-coercivity approach in
\cite{Miah2026} concerns that class. The present argument uses
regular Coxeter covers and the homology of their truncated boundary.

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}